\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Effective bounds for Collatz cycles with five or six rotation mismatches}
\author{Sami Gashi}
\date{21 December 2026}
\usepackage[T1]{fontenc}
\usepackage[scale=0.91]{tgheros}
\usepackage{newpxtext}
\usepackage{amsmath,amsthm,mathtools,newpxmath}
\usepackage[letterpaper,top=0.98in,bottom=1.03in,left=1.12in,right=1.12in,headheight=24pt,headsep=19pt,footskip=32pt]{geometry}
\usepackage{microtype,booktabs,graphicx,xcolor,enumitem,fancyhdr,array}
\usepackage[unicode]{hyperref}
\definecolor{ink}{HTML}{152B3A}
\definecolor{accent}{HTML}{00635F}
\definecolor{graytext}{HTML}{485F6B}
\definecolor{rulegray}{HTML}{B2C6C8}
\definecolor{wash}{HTML}{EFF6F5}
\hypersetup{pdftitle={Effective bounds for Collatz cycles with five or six rotation mismatches},
 pdfsubject={Number theory. Preprint, version 1.0},pdfauthor={Sami Gashi},
 pdfkeywords={Collatz cycles, rotation distance, Diophantine approximation, Lean 4},colorlinks=true,
 linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true}
\newcommand{\smallcapline}[1]{{\sffamily\fontsize{8.2}{10}\selectfont\bfseries #1}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\setlist[itemize]{noitemsep,topsep=3pt,leftmargin=16pt}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,leftmargin=20pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-1.7ex plus -.2ex minus -.1ex}{.7ex}
{\normalfont\sffamily\fontsize{16}{18}\selectfont\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.15ex}{.3ex}
{\normalfont\sffamily\fontsize{11.3}{13.5}\selectfont\bfseries\color{accent}}}
\renewcommand{\@seccntformat}[1]{\textcolor{accent}{\csname the#1\endcsname}\hspace{.65em}}
\makeatother
\newcommand{\pg}[1]{\clearpage\markright{#1}}
\newcommand{\key}[1]{\textcolor{ink}{\textbf{#1}}}
\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}
\newcommand{\where}[1]{\par\medskip{\raggedright\color{graytext}\footnotesize\smallcapline{LEAN}\quad #1\par}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\lgx}{\log_2}

\newcommand{\ee}{\mathcal E}
\newcommand{\cost}{\mathcal C}
\newcommand{\magv}{\mathcal M}

\newcommand{\lcm}{\operatorname{lcm}}

\newtheoremstyle{paper}{5pt}{4pt}{\normalfont}{}{\sffamily\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\arm}[1]{https://github.com/stgoa/collatz/blob/07a0b5f833b023ce847e7eae05e54e1b0eabada7/areas/cycles/#1}
\begin{document}
\color{ink}
\thispagestyle{first}
{\color{accent}\smallcapline{NUMBER THEORY\enspace / \enspace FORMALIZED MATHEMATICS}\hfill
 \color{graytext}\smallcapline{PREPRINT\enspace 1.0}}\par
\vspace{6pt}
{\color{accent}\hrule height 1.5pt}
\vspace{12pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont Effective bounds for Collatz cycles with\\[2pt] five or six rotation mismatches\par}
\vspace{7pt}
{\sffamily\bfseries\large Sami Gashi\hfill
 \normalfont\sffamily\small\color{graytext}21 December 2026\par}
\vspace{-2pt}
{\sffamily\small\color{graytext}Independent Researcher\hfill
 \href{https://orcid.org/0009-0001-8811-0399}{ORCID\enspace 0009-0001-8811-0399}\par}
\vspace{10pt}
\begingroup\small
\key{Abstract.}
Record the number of halvings between each pair of successive odd inputs in a positive Collatz cycle. Suppose that the resulting circular word differs from one of its nonidentity rotations in exactly five or six positions. We give an explicit upper bound on the number of odd inputs in a least period, with no restriction on the order of the rotation or the sizes of the differences. Comparing two traversals of the cycle yields a short integer relation. Finite certificates show that its largest term grows with the period while the product of its factors away from 2 and 3 stays small relative to that term. An effective subspace theorem and an induction on the number of terms then bound the period. The accompanying Lean~4 formalization proves the bound.\par
\endgroup
\vspace{6pt}
\section{Statement and scope}\label{sec:intro}
For a positive integer $n$ let $C(n)=n/2$ for $n$ even and $C(n)=3n+1$ for $n$ odd. Consider a cycle other than $1,4,2$ and start it at its minimum $m$. Let $k$ be the least positive return time. Among the inputs $C^i(m)$ for $0\le i<k$, let $a$ be the number of odd inputs and $b=k-a$ the number of even inputs.

Write $x_0=m$ and $3x_i+1=2^{e_i}x_{i+1}$ with $x_{i+1}$ odd, so $x_a=x_0$ and $\sum_{i=0}^{a-1}e_i=b$. For each shift $0<j<a$, define its distance by
\[
 d(j)=\#\{i\in\{0,\ldots,a-1\}:e_i\ne e_{(i+j)\bmod a}\}.
\]
\begin{thm}\label{th:main}
If there is a shift $j$ with $0<j<a$ and $d(j)\in\{5,6\}$, then
\begin{equation}\label{eq:ceiling}
 a < 20{,}000{,}000(3+24B),\qquad B=2^{\ee},\quad
 \ee=192^{52}\cdot 80000^4\cdot 18^3 .
\end{equation}
\end{thm}
The bound counts odd inputs in one least period. A difference of any size counts once. The theorem leaves open the existence of shorter cycles, cycles without such a shift and trajectories that never repeat. The Collatz conjecture remains open.

\subsection*{Why a bound is possible}
A long word with few mismatches must have a long run of agreement with its shifted copy. On each run the additive contributions cancel when we subtract the recurrences. The sizes of the remaining discrepancies can still grow with the period. We use both visits to the cycle minimum to force a single integer equation that satisfies two competing size constraints. This is the step that connects the number of disagreements to the length of the cycle.

{\small\color{graytext}\textbf{Keywords.} Collatz cycles, rotation distance, effective Diophantine approximation, Lean~4.\par}

\pg{THE ROTATION CONDITION}
\section{Which cycles does the theorem cover?}\label{sec:coverage}
A positive even minimum would have a smaller successor. Thus $m$ is odd, and $m>1$ since a cycle containing 1 is standard. The states before a first return are distinct. Indeed, equality at times $u<v<k$ gives an earlier return at $u+k-v$. Consequently a nonzero shift of the $a$ odd states always pairs distinct states. Both copies traverse the full cycle in ordinary chronological order, even when $\gcd(a,j)>1$.

\subsection{One shift suffices}
The condition involves a particular shift. On a symbolic word, the least distance over all shifts can be smaller than the distance at that shift. Consider the symbolic word in Figure~\ref{fig:word}. Its distances at shifts one through seven are $3,5,7,8,7,5,3$. Only the shifts two and six meet the hypothesis, and neither is coprime to eight.

\begin{center}
\begingroup\setlength{\unitlength}{1pt}\sffamily
\resizebox{.99\linewidth}{!}{%
\begin{picture}(448,111)
\put(2,98){\makebox(0,0)[l]{\color{graytext}\fontsize{8}{8}\selectfont\bfseries POSITION}}
\put(2,72){\makebox(0,0)[l]{\color{ink}\fontsize{10}{10}\selectfont\bfseries Original}}
\put(2,45){\makebox(0,0)[l]{\color{ink}\fontsize{10}{10}\selectfont\bfseries Shift by 2}}
\put(2,20){\makebox(0,0)[l]{\color{graytext}\fontsize{9}{9}\selectfont Comparison}}
\put(121.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 0}}
\put(121.5,72){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(121.5,45){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(121.5,20){\makebox(0,0)[c]{\color{graytext}\fontsize{8}{8}\selectfont same}}
\put(164.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 1}}
\put(164.5,72){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(164.5,45){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(164.5,20){\makebox(0,0)[c]{\color{graytext}\fontsize{8}{8}\selectfont same}}
\put(187,31){\color{wash}\rule{41pt}{58pt}}
\put(102,7){\color{accent}\rule{125pt}{1pt}}
\put(102,7){\color{accent}\rule{1pt}{4pt}}
\put(226,7){\color{accent}\rule{1pt}{4pt}}
\put(207.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 2}}
\put(207.5,72){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(207.5,45){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(207.5,20){\makebox(0,0)[c]{\color{accent}\fontsize{8}{8}\selectfont\bfseries differs}}
\put(230,31){\color{wash}\rule{41pt}{58pt}}
\put(231,7){\color{accent}\rule{39pt}{1pt}}
\put(231,7){\color{accent}\rule{1pt}{4pt}}
\put(269,7){\color{accent}\rule{1pt}{4pt}}
\put(250.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 3}}
\put(250.5,72){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(250.5,45){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(250.5,20){\makebox(0,0)[c]{\color{accent}\fontsize{8}{8}\selectfont\bfseries differs}}
\put(293.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 4}}
\put(293.5,72){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(293.5,45){\makebox(0,0)[c]{\color{ink}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(293.5,20){\makebox(0,0)[c]{\color{graytext}\fontsize{8}{8}\selectfont same}}
\put(316,31){\color{wash}\rule{41pt}{58pt}}
\put(274,7){\color{accent}\rule{82pt}{1pt}}
\put(274,7){\color{accent}\rule{1pt}{4pt}}
\put(355,7){\color{accent}\rule{1pt}{4pt}}
\put(336.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 5}}
\put(336.5,72){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(336.5,45){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 3}}
\put(336.5,20){\makebox(0,0)[c]{\color{accent}\fontsize{8}{8}\selectfont\bfseries differs}}
\put(359,31){\color{wash}\rule{41pt}{58pt}}
\put(360,7){\color{accent}\rule{39pt}{1pt}}
\put(360,7){\color{accent}\rule{1pt}{4pt}}
\put(398,7){\color{accent}\rule{1pt}{4pt}}
\put(379.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 6}}
\put(379.5,72){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 2}}
\put(379.5,45){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(379.5,20){\makebox(0,0)[c]{\color{accent}\fontsize{8}{8}\selectfont\bfseries differs}}
\put(402,31){\color{wash}\rule{41pt}{58pt}}
\put(403,7){\color{accent}\rule{39pt}{1pt}}
\put(403,7){\color{accent}\rule{1pt}{4pt}}
\put(441,7){\color{accent}\rule{1pt}{4pt}}
\put(422.5,98){\makebox(0,0)[c]{\color{graytext}\fontsize{9}{9}\selectfont 7}}
\put(422.5,72){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 3}}
\put(422.5,45){\makebox(0,0)[c]{\color{accent}\fontsize{12}{12}\selectfont\bfseries 1}}
\put(422.5,20){\makebox(0,0)[c]{\color{accent}\fontsize{8}{8}\selectfont\bfseries differs}}
\put(0,31){\color{rulegray}\rule{446pt}{0.6pt}}
\put(0,89){\color{rulegray}\rule{446pt}{0.6pt}}
\end{picture}%
}\endgroup
\end{center}
\vspace{-5pt}
\refstepcounter{figure}\label{fig:word}
{\small\key{Figure \thefigure.} Each bracket ends at a mismatch. The five consecutive blocks have lengths $3,1,2,1,1$. This is an example of the indexing convention. It makes no claim of realization by an integer cycle.\par}
\subsection{Finiteness}
\begin{cor}\label{cor:finite}
Up to the choice of initial state, only finitely many nonstandard positive cycles admit a shift with exactly five or six mismatches.
\end{cor}
\begin{proof}
Multiplying the $a$ odd-step identities gives $2^b=\prod_i(3+1/x_i)$, so $3^a<2^b\le4^a$. Thus $b\le2a$, and the theorem bounds the length and total of the positive integer word $(e_i)$. For a fixed word, set $t_h=\sum_{i<h}e_i$. Iteration gives
\[
 (2^b-3^a)x_0=\sum_{h=0}^{a-1}3^{a-1-h}2^{t_h}.
\]
The left coefficient is positive. Each word therefore determines at most one initial value.
\end{proof}
\subsection{The role of the shift}
For a half-turn every mismatch occurs in an opposite pair, so the distance is even. Five mismatches require a different shift. Theorem~\ref{th:main} places no further restriction on the shift. A distance of four alone gives no conclusion here.

\pg{PRIOR WORK AND METHODOLOGY}
\section*{Prior work and methodology}
\phantomsection\addcontentsline{toc}{section}{Prior work and methodology}
\subsection*{Which quantity is bounded?}
Brox~\cite{brox} counts descending odd steps. Simons and de Weger~\cite{sdw} and Hercher~\cite{hercher} study the number of local minima for the shortcut map. A long run of equal exponents greater than one contributes many descents, yet shifting by one preserves all the entries in the interior of that run. The number of mismatches therefore measures a different feature of the word.

Two other distinctions matter. A comparison of binary parity words~\cite{shortcut} uses a different time index. A bound involving the sum of the absolute differences between two copies~\cite{variation} also depends on the sizes of the changes. Comparing an entry $2$ with $12$ contributes ten to that sum and one to $d(j)$.

\subsection*{Finiteness and an explicit ceiling}
Armstrong's research notebook~\cite{armq} asks whether each fixed upper bound on
$\min_{0<j<a}d(j)$ leaves only finitely many cycles. A half-turn argument treats six mismatches~\cite{arm6}. A second argument allows general shifts with at most five mismatches if there is an index $h$ with $\sum_{i\ne h}(e_i-1)\le a/50$~\cite{arm5}. We use the paired quotients of~\cite{arm6}.

A draft dated 15 December 2026~\cite{fixed} proposes finiteness for every fixed upper bound on the minimum distance. If correct, that statement implies Corollary~\ref{cor:finite}, since a witnessing shift gives $\min_{0<j<a} d(j)\le6$. It supplies no numerical ceiling for the last possible period. Theorem~\ref{th:main} gives such a ceiling for the two exact counts. Its proof is independent of the proposed argument. It does not cover the full condition $\min_{0<j<a} d(j)\le6$.

\subsection*{Structure of the proof}
Section~\ref{sec:road} reduces the theorem to two propositions. The first extracts a short list of integers from a long cycle. The second gives a ceiling on their absolute values. Sections~\ref{sec:relation}--\ref{sec:induction} prove the second proposition first. Sections~\ref{sec:orbit}--\ref{sec:normalize} then prove that the cycle supplies a list satisfying all the required inequalities at once.

\subsection*{Methodology}
Sami Gashi selected the question, directed the research, contributed to the design of the approach and the development of the proof, checked the mathematical argument and revised the manuscript. The author takes responsibility for the work.

The author used Astra~6.2 extensively in deriving the cycle reductions and quantitative estimates, developing the Lean code and drafting the text. AI tools also assisted with literature searches, numerical tests and attempts to falsify the argument. A separate AI-assisted review reconstructed the arithmetic of the certificates and compared the formal statement with the ordinary cycle definition. OpenAI Codex assisted with the literature comparison, editing and preparation of version~1.0.

The finite case computations are part of the proof. Section~\ref{sec:formal} identifies the precise scope of the Lean and Nanoda checks. The paper has not undergone independent human peer review.

\pg{REDUCTION TO A HEIGHT ESTIMATE}
\section{Two ingredients for the period bound}\label{sec:road}
For a nonzero integer $v$ let
\[
 R(v)=\frac{|v|}{2^{\nu_2(|v|)}3^{\nu_3(|v|)}}=
       \prod_{\substack{p\ \mathrm{prime}\\p\nmid 6}} p^{\nu_p(|v|)} .
\]
This is the largest positive divisor of $|v|$ coprime to 6. It retains every power of each prime other than 2 and 3. For example, $R(25)=25$ and $R(-150)=25$. In particular $R$ is multiplicative, even on factors that share a prime.

\begin{prop}[Cycle extraction]\label{prop:extract}
Suppose $a\ge 2^{40}$ and the cycle satisfies the shift hypothesis of Theorem~\ref{th:main}. There are $r+1$ nonzero integers $v_0,\ldots,v_r$, where $2\le r\le5$, with greatest common divisor one and sum zero. No nonempty proper subsum is zero. For this same tuple put $H=\max_i|v_i|$ and $P=\prod_iR(v_i)$. Then
\begin{equation}\label{eq:both}
 2^a < H^{1000},\qquad P^{10000}<H^{9999}.
\end{equation}
\end{prop}
Sections~\ref{sec:orbit}--\ref{sec:normalize} prove this proposition with explicit finite certificates in the formal supplement. The second inequality can fail for an arbitrary local equation, even after imposing coprimality and nondegeneracy. The proof must choose an equation using information from the entire cycle.

\begin{prop}[Height bound]\label{prop:height}
With $B$ as in \eqref{eq:ceiling} put $K=2^{6B}$. Any primitive zero-sum tuple of three to six nonzero integers with no nonempty proper zero subsum and $P^{10000}<H^{9999}$ satisfies
\begin{equation}\label{eq:height}
 H < (5K^4)^{20000} < 2^{20000(3+24B)} .
\end{equation}
\end{prop}
The relevant result of Evertse~\cite[Corollary~1]{evertse} gives qualitative finiteness. We need a bound on the largest height, so we track the constants in an induction using an effective form of the subspace theorem. Sections~\ref{sec:relation}--\ref{sec:induction} give that argument.

\begin{proof}[Proof of Theorem~\ref{th:main} from the propositions]
If $a<2^{40}$, the claim follows already from $B\ge200000$. Otherwise apply Proposition~\ref{prop:extract} and then Proposition~\ref{prop:height}. In base two,
\[
 a<1000\lgx H < 1000\cdot20000(3+24B).
\]
The first strict inequality is where the lower bound on the height enters. This proves \eqref{eq:ceiling}.
\end{proof}
\key{Notation.} We use $\ln$ for the natural logarithm. All heights in the block comparison are measured with $\lgx$. The normalized tuple height $H$ is an integer, before taking logarithms.

\pg{AN EFFECTIVE RELATION}
\section{A small relation in at most five variables}\label{sec:relation}
Call an integer list $x=(x_1,\ldots,x_r)$ \emph{admissible} if every nonempty selection of its positions, including the full list, has nonzero sum. Throughout Sections~\ref{sec:relation} and~\ref{sec:induction} write
\[
 \begin{gathered}
 s=\sum_i x_i,\qquad X=\max_i|x_i|,\qquad g=\gcd_i|x_i|,\\
 G(x)=g/R(g),\qquad U(x)=G(x)R(s)\prod_i R(x_i).
 \end{gathered}
\]
The entries and their sum $s$ are nonzero and can have either sign. Their absolute values, all the factors $R$, and $X,g,G(x),U(x)$ are positive. Let
\[
 \varepsilon=1/80000,\qquad A=2^{73728},\qquad K=2^{6B}.
\]

\begin{lem}\label{lem:relation}
For a primitive admissible list of length $2\le r\le5$, suppose
\begin{equation}\label{eq:hard}
 X>K,\qquad U(x)^{80000}X<X^{80000}.
\end{equation}
There is a nonzero integer vector $\beta$ such that $\sum_i\beta_i x_i=0$ and $\max_i|\beta_i|\le A$.
\end{lem}
\begin{proof}
Use the effective subspace theorem in the version of~\cite{abc}. The field is $\Q$, the absolute values are the ordinary one and those at 2 and 3, with $|p|_p=p^{-1}$. Set $M_v=\max_i |x_i|_v$. Primitivity gives $M_v=1$ at every finite place, so the projective multiplicative height equals $X$.

At each of the three places choose an index attaining $M_v$. Replace that coordinate form by the sum form, leaving the other rows unchanged. Adding those other rows to the chosen row preserves determinant one. The maximizing index may depend on $v$. All forms come from a list of $r+1$ forms of affine logarithmic height zero.

For a nonzero integer $u$, the product $|u|_\infty|u|_2|u|_3$ equals $R(u)$. Dividing all $r$ rows at each place by the local maximum gives the product
\begin{equation}\label{eq:place}
 \prod_{v\in\{\infty,2,3\}}\frac{|s|_v\prod_i|x_i|_v}{M_v^{r+1}}
 =\frac{U(x)}{X^{r+1}}< X^{-r-\varepsilon}.
\end{equation}
The extra power of $M_v$ accounts for the removed coordinate. The strict inequality is exactly the second condition of \eqref{eq:hard}.

For the theorem parameter $t=79999$, the coefficient multiplying $1+\ln 2+\ln 3$ in the required log-height threshold is at most
\[
 2^{[16(2r+2)]^{3r+37}(t+1)^4
      (\lfloor\lgx(2(t+1))\rfloor+1)^3}\ \le\ B .
\]
Indeed the three relevant bounds are $192$, $52$ and $18$. Also $\ln X>6B\ln2>B(1+\ln6)$. The theorem gives a nonzero rational normal of logarithmic projective height at most $4^r(r+1)^2\le36864$. Clear its denominators and divide out the gcd. Its new maximum absolute entry is at most $\exp(36864)\le A$, using $\ln2>1/2$.
\end{proof}

\pg{CANCELLATION}
\section{A cancellation estimate with explicit loss}\label{sec:induction}
\begin{lem}\label{lem:ind}
Every admissible list of length $1\le r\le5$ satisfies
\begin{equation}\label{eq:ind}
 X\le K^{r-1}U(x)X^{(r-1)\varepsilon}.
\end{equation}
\end{lem}
\begin{proof}
Induct on $r$. For one entry, $U(x)=X R(x_1)\ge X$. At a fixed length we may first prove the primitive case. Indeed, if $x=g x'$ and $x'$ is primitive, then $X=gX'$ and $U(x)=g R(g)^r U(x')$. Multiplying the primitive bound by $g$ gives the claim, since $R(g)\ge1$ and $X\ge X'$.

Take $r\ge2$ and $g=1$. If $X\le K$ or $U(x)\ge X^{1-\varepsilon}$ then \eqref{eq:ind} follows immediately. Otherwise apply Lemma~\ref{lem:relation}. Choose $c=\beta_k\ne0$, set $d_i=c-\beta_i$, and observe that $\sum d_ix_i=cs\ne0$. Take a smallest set $I$ with $\sum_{i\in I}d_ix_i=cs$. Its complement $J$ contains $k$. Thus
\[
 y=(d_ix_i)_{i\in I},\qquad z=(x_i)_{i\in J}
\]
are nonempty and strictly shorter. A zero subsum in $y$ could be deleted, contrary to minimality. The list $z$ inherits admissibility from $x$.

Put $T=\sum_{j\in J}x_j$, $Y=\max|y_i|$, $Z=\max|z_j|$ and $D=\prod_{i\in I}|d_i|$. We have
\begin{equation}\label{eq:scaling}
 cT=-\sum_{i\in I}\beta_i x_i,\qquad X|cT|\le rA YZ.
\end{equation}
If a maximum occurs on $I$, then $X\le Y$ and $|T|\le rZ$. Otherwise $X=Z$ and the displayed identity gives $|cT|\le rA Y$.

\key{Common divisors.} Write $G_y=G(y)$, $G_z=G(z)$ and $Q=G_y/\gcd(G_y,D)$. Since $G_y\mid Dx_i$ on $I$, we have $Q\mid x_i$ there. The gcd of $Q,G_z$ divides every parent entry and is supported on 2 and 3, hence divides $G(x)$. Their lcm divides $|cT|$ by \eqref{eq:scaling}. It is coprime to $R(T)$, so its product with $R(T)$ still divides $|cT|$. Consequently
\[
 G_yG_zR(T)\le D G(x)|cT|.
\]
The child sums are $cs$ and $T$. Also $R(cs)\le A R(s)$, and the two child products of $R$ are bounded together by $D\prod_i R(x_i)$. Combining with \eqref{eq:scaling} gives
\begin{equation}\label{eq:merge}
 XU(y)U(z)\le r A^2D^2U(x)YZ\le L U(x)YZ,\qquad L=5A^2(2A)^{10}.
\end{equation}
Apply the induction hypothesis to $y,z$. Their exponents add to $(r-2)\varepsilon$, and $Y,Z\le2AX$. Cancel the positive $U(y)U(z)$ in \eqref{eq:merge} to get
\[
 X\le LK^{r-2}U(x)(2AX)^{(r-2)\varepsilon}.
\]
Now $2AL<2^{14+13\cdot73728}\le K$ since $B\ge200000$. As $(r-2)\varepsilon<1$ and $X\ge1$, this proves \eqref{eq:ind}.
\end{proof}

\pg{HEIGHT AND ORBIT ESTIMATES}
\begin{proof}[Proof of Proposition~\ref{prop:height}]
Remove one term from the zero-sum tuple. The remaining list $x$ is admissible. Any divisor common to its entries also divides the omitted term, which is $-s$. Hence $g=1$, $U(x)=P$, and $X\le H\le rX\le5X$. Apply Lemma~\ref{lem:ind} and the strict saving on $P$ to obtain
\[
 H\le 5K^4 P H^{4/80000}<5K^4 H^{9999/10000+4/80000}.
\]
The unused exponent is $1/20000$. Therefore $H^{1/20000}<5K^4<2^{3+24B}$, as claimed.
\end{proof}

\section{Estimates from one complete cycle}\label{sec:orbit}
We now prove Proposition~\ref{prop:extract}. We first specify two inputs from the formal supplement. These concern actual integer cycles and do not use the effective subspace theorem. Put $\alpha=\lgx 3$ and $\ell=\lfloor\lgx a\rfloor+1$.

\begin{lem}[Cycle estimates]\label{lem:orbit}
If $a$ and $b$ count the odd and even inputs of the least period of a nonstandard cycle with minimum $m$, then
\begin{equation}\label{eq:global}
 3^a<2^b\le2\cdot3^a,\qquad m+1\le2^{157\ell+631}.
\end{equation}
\end{lem}
\begin{proof}
With $\Lambda=b\ln2-a\ln3$, multiplication of the odd recurrences yields
\[
 0<3\Lambda=3\sum_{i=0}^{a-1}\ln\left(1+\frac1{3x_i}\right)
 <\sum_{i=0}^{a-1}\frac1{x_i}\le\frac{a}{m}.
\]
The reciprocal-sum estimate in the supplement gives $\sum_i1/x_i<207/100<3\ln2$. Thus $\Lambda<\ln 2$. The second input is the integer log-gap estimate
$\Lambda>2^{-156\ell-630}$ for $a\le b\le2a$, $a\le2^\ell$ and $\Lambda>0$. These bounds give $3m<a2^{156\ell+630}$, which implies the displayed minimum bound. Appendix~\ref{sec:inputs} describes the proofs of the two inputs and the corresponding formal declarations.
\end{proof}

For any rotated odd start $z$, let $z'$ follow after $h\le a$ odd steps with total halving count $t$. The recurrence gives $3^h z\le2^t z'$. Applying the same inequality to the complementary arc and using \eqref{eq:global} gives
\begin{equation}\label{eq:prefix}
 0\le \lgx z'-(\lgx z+\alpha h-t)\le1.
\end{equation}
The one-bit error applies to an entire prefix of the circuit.

For $a\ge2^{40}$ define $\eta=\lgx m+2$ in the five-block case and $\eta=157\ell+637$ in the six-block case. Both satisfy
\[
 \lgx m+2\le\eta,\qquad 2^{20}\eta\le a,\qquad m\le 2^a .
\]
For the middle inequality it suffices to check $2^{20}(157\ell+637)\le2^{\ell-1}$ at $\ell=41$ and then double the right side at each step. In the six-block case $6a<2^\eta$ as well.

\pg{PAIRED BLOCKS}
\section{Equations from a rotated pair}\label{sec:blocks}
Fix a witnessing shift $j$. Write $q$ for its mismatch count, either 5 or 6. Compare the sequences $x_h$ and $x_{h+j}$ along the original time order. Cut the circular list immediately after every disagreement. This gives $q$ blocks of positive lengths $L_i$, indexed cyclically from 0 to $q-1$, with $\sum_iL_i=a$. Each block ends with a mismatch and has no earlier one.

Assign the input of a step to its block, including the last input. The output of the last step belongs to the next block. Number the blocks so that the first copy encounters $m$ in block 0. Let the second encounter $m$ in block $\tau$. A minimum at a cut therefore belongs to the block starting at that cut. The two minima may be in the same block.

\subsection{The signed quotient}
Write $X_i^0,X_i^1$ for the two odd inputs at the start of block $i$ and $i'=(i+1)\bmod q$. Superscripts $0,1$ on states and excesses label the two copies. Let $F_i$ be the sum of the common exponents followed by the smaller of the two final exponents. On copy $t$ the total halving count is $F_i+d_i^t$, where one excess is zero and the other is the positive integer $J_i$. In particular $F_i\ge L_i$.

With prefix halving sums $s_h$ within the block, including $s_0=0$, iteration gives
\[
 2^{F_i+d_i^t}X_{i'}^t=3^{L_i}X_i^t+
 \sum_{h=0}^{L_i-1}3^{L_i-1-h}2^{s_h}.
\]
The sum omits the last exponent, so it is identical in both copies, including when $L_i=1$. Subtract to obtain
\[
 3^{L_i}(X_i^1-X_i^0)=2^{F_i}
     (2^{d_i^1}X_{i'}^1-2^{d_i^0}X_{i'}^0).
\]
Thus $Q_i=(X_i^1-X_i^0)/2^{F_i}$ is an integer. It is odd and nonzero since the bracket on the right is odd. The quotient can have either sign.

\subsection{Two choices of endpoint}
Choose $v\in\{0,1\}$, write $u=X_{i'}^v$, and set $f=F_{i'}+d_i^{1-v}$. Substitution of $X_{i'}^1-X_{i'}^0=2^{F_{i'}}Q_{i'}$ gives
\begin{equation}\label{eq:single}
 \underbrace{3^{L_i}Q_i}_{A_i}
 + \underbrace{(-2^{d_i^1}u)}_{D_i}
 + \underbrace{2^{d_i^0}u}_{D_i'}-2^f Q_{i'}=0 .
\end{equation}
Call the last term the terminal term. The two middle terms may be kept separate or replaced by their sum, of absolute value $(2^{J_i}-1)u$. We refer to these choices as split and folded.

\key{A local test.} The odd trajectory $7,11,17,13,5$ allows a comparison of the starts 7 and 17. Here $L_i=F_i=1$, $Q_i=5$, $F_{i'}=Q_{i'}=1$. The two choices in \eqref{eq:single}, up to order, give
\[
 (15,-4,-22,11)\quad\text{and}\quad(15,-2,-26,13).
\]
The respective pairs $(H,P)$ are $(22,605)$ and $(26,845)$. Both fail the second inequality in \eqref{eq:both}. The rest of the proof uses information that a local path does not provide.
\where{The cut convention and endpoint identities are implemented in \code{FiveRunCut}, \code{FiveRunIndex}, \code{AnyRunCircuit}, \code{ThreeLapLocal} and \code{AnyRunIdentity}.}

\pg{NONDEGENERACY}
\section{Which equations have no zero proper subsum?}\label{sec:join}
A zero-sum relation is \emph{nondegenerate} if no nonempty proper selection of its positions sums to zero. It suffices to check all nonempty selections that omit the terminal term. A vanishing proper selection that includes it would have a nonempty vanishing complement.

\subsection{One block}
In \eqref{eq:single} each of $A_i,D_i,D'_i$ is nonzero. Every odd state in a cycle is prime to 3, since it follows from $3x+1$ by division by a power of two. Hence $3\mid A_i$ and $3\nmid D_iD'_i$. The sum $D_i+D_i'$ is nonzero as $J_i>0$. Finally the triple sums to $2^f Q_{i'}\ne0$. This checks every selection. Folding preserves nondegeneracy because a folded term represents the selection of both terms together.

\subsection{Two consecutive blocks}
The six-mismatch case also uses adjacent equations. Write $i''=(i'+1)\bmod q$, choose $w=X_{i''}^{v'}$ independently, and put $f'=F_{i''}+d_{i'}^{1-v'}$. Multiply the first equation by $C=3^{L_{i'}}$ and the second by $2^f$. The middle quotient cancels. Before folding, the resulting list is
\begin{equation}\label{eq:pair}
 CA_i,\quad CD_i,\quad CD'_i,\quad
 -2^{d_{i'}^1}W,\quad 2^{d_{i'}^0}W,\quad -2^{f+f'}Q_{i''},
 \qquad W=2^f w .
\end{equation}
Use this list only when the \emph{second} block has $L_{i'}\ge\eta$. Then $C>6a$ by Section~\ref{sec:orbit}. Each of the two new middle terms is a unit modulo 3. Their sum is $\pm W(2^{J_{i'}}-1)$.

Suppose $C\mid 2^{J_{i'}}-1$. Then $J_{i'}$ is even. Write it as $2\cdot3^h t$ with $3\nmid t$. The expansion of $(1+3^r v)^3$ for $3\nmid v$ and $r\ge1$ shows that cubing raises the 3-adic order of the difference from one by exactly one. Raising to the power $t$ preserves that order. Starting from $4=1+3$ gives
\[
 \nu_3(2^{J_{i'}}-1)=h+1,\qquad
 C\le 3^{h+1}\le 3J_{i'}/2\le 3a ,
\]
a contradiction. Here $J_{i'}\le b\le2a$.

A zero selection omitting the terminal term cannot use either new term, since no nonempty choice of the pair vanishes modulo $C$. Dividing the rest by $C$ reduces to the single block. Either residual pair can now be folded.

\subsection{A join that would fail without the length condition}
Compare the two local odd paths $209\to157\to59\to89$ and $157\to59\to89\to67$. The first block has excesses $(0,1)$ and the second has $(2,0)$. The next step fixes $F_{i''}=1$ and $Q_{i''}=15$. Taking $u=w=59$ gives $f=f'=1$ and the raw list
\[
 (-117,-354,177,-118,472,-60).
\]
Its total is zero, but so is $-117+177-60$. Here $L_{i'}=1$ and the new pair sums to $354$, a multiple of $3^{L_{i'}}$. This local calculation illustrates precisely the failure excluded by the guard.

\pg{THE HEIGHT INEQUALITIES}
\section{Encoding the search for a suitable equation}\label{sec:rows}
For each allowed list of raw terms $T_\lambda$ fix a presentation
\[
 |T_\lambda|=2^{u_\lambda}3^{w_\lambda}c_\lambda,\qquad
 c_\lambda\in\Z_{>0},\qquad V=\prod_\lambda c_\lambda .
\]
The factors $c_\lambda$ keep the absolute boundary quotients and endpoint coefficients intact. Thus a split pair with endpoint $u$ contributes $u^2$ to $V$, and a folded pair contributes $(2^{J_i}-1)u$. The multiplier powers in \eqref{eq:pair} do not contribute to $V$. We seek a list and one term of magnitude $H_0$ on it such that
\begin{equation}\label{eq:raw}
 2^a V^{1000}<H_0^{1000}.
\end{equation}

\subsection{Coordinates and constraints}
Let $\sigma_i$ indicate which copy pays the positive excess, so $d_i^t=J_i$ for $t=\sigma_i$ and zero otherwise. Define
\[
 E_i=F_i-L_i,\quad W_i=\alpha L_i,\quad G_i=\lgx|Q_i|,\qquad
 p_0^t=\lgx X_0^t,\quad p_{i+1}^t=p_i^t+W_i-F_i-d_i^t .
\]
The $p$'s approximate the two log heights. For closure we compute $p_q^t$ without reducing the index. For an endpoint at a block boundary we use $p_{i'}^t$ with the cyclic index, including $p_0^t$ at a wrap.

For fixed $(\sigma,\tau)$ the certificate coordinates are the five lists $L,E,W,J,G$, the two initial heights and $\eta$, all nonnegative. There are $5q+3$ such coordinates. For each qualifying cycle with $a\ge 2^{40}$ they satisfy
\begin{align}
 &a=\textstyle\sum_i L_i>0,\quad a\ge 2^{20}\eta,\quad
    19L_i\le12W_i,\quad17W_i\le27L_i, \label{eq:rows1}\\
 &p_0^0\le E_0+\eta,\quad p_\tau^1\le E_\tau+\eta,\quad
    0\le p_0^t-p_q^t\le\eta,\quad p_i^t\ge-\eta,\label{eq:rows2}\\
 &F_i+G_i\le p_i^0+\eta\quad\text{or}\quad
    F_i+G_i\le p_i^1+\eta .\label{eq:dir}
\end{align}
The slope bounds follow from $2^{19}\le3^{12}$ and $3^{17}\le2^{27}$. Equation~\eqref{eq:prefix} gives $p_i^t\le\lgx X_i^t\le p_i^t+1$ and the closure inequalities. If the minimum occurs $h<L_i$ steps into block $i$, the first $h$ steps use at most $h+E_i$ halvings. Thus $3^h X_i^t\le 2^{h+E_i}m$, whence $p_i^t\le E_i+\lgx m$. This works also at $h=0$. Finally $2^{F_i}|Q_i|\le\max(X_i^0,X_i^1)$ proves \eqref{eq:dir}. Neither the shift order nor an assumed upper bound on the individual jumps is used in these rows.

\where{See \code{coreRows} in \code{FiveRunRows.lean} in the five-block model and \code{Data.Core} in \code{SixAtlas.lean} for the six-block model. The symbol $W_i$ here is the coordinate called $R_i$ in the code.}

\pg{FINITE CERTIFICATES}
\section{Certifying the strict inequality}\label{sec:cert}
Suppose \eqref{eq:raw} fails for every allowed list and candidate term. If $\cost\ge\lgx V$ and $\magv\le\lgx H_0$ for the same choice, failure implies the linear inequality
\begin{equation}\label{eq:failure}
 a+1000(\cost-\magv)\ge0 .
\end{equation}
We give the rows explicitly. Given a block $i$, endpoint log estimate $U=p_{i'}^v$ and a flag $\delta$ equal to 1 for split and 0 for folded, set
\[
 c_i^\delta(U)=
 \begin{cases}J_i+U+\eta&\delta=0,\\2(U+\eta)&\delta=1,\end{cases}
 \qquad m_i^\delta(U)=J_i+U-(1-\delta)\eta .
\]
The first function bounds above the log contribution to $V$. The second bounds below the log of the larger split term or the folded term. Here $2^{J_i}-1\ge2^{J_i-1}$ and $\eta\ge1$.

\subsection{One block}
For each $i,v$ and permitted $\delta$ take
\[
 \cost=G_i+G_{i'}+c_i^\delta(U),\qquad
 \magv\in\{W_i+G_i,\ f+G_{i'}\}.
\]
For $\delta=1$ add the choice $\magv=J_i+U$. With five blocks use only $\delta=1$, giving 30 rows. With six blocks use both flags, giving 60 rows. A folded one-block residual is never used as the candidate term.

\subsection{Two blocks in the six-mismatch case}
For $L_{i'}\ge\eta$, choose $v,v'$ and flags $\delta,\delta'$ independently. Write $U'=p_{i''}^{v'}$. Use the powers $f,f'$ from Section~\ref{sec:join}. The rows for \eqref{eq:pair} are
\begin{align*}
 \cost &= G_i+G_{i''}+c_i^\delta(U)+c_{i'}^{\delta'}(U'),\\
 \magv &\in\{W_i+W_{i'}+G_i,\ W_{i'}+m_i^\delta(U),\\
        &\hspace{41mm} f+m_{i'}^{\delta'}(U'),\ f+f'+G_{i''}\}.
\end{align*}
This gives 64 rows for each eligible starting block. Each row refers to a specific equation and term. A violation of any row proves \eqref{eq:raw} for that equation.

\subsection{Coverage}
There are $q\,2^q$ initial choices of the excess pattern and the location of the second minimum. Keeping impossible patterns in the list only enlarges the system to check. At a direction split use the two alternatives in \eqref{eq:dir}. At a length split use $\eta-L_i\ge0$ and $L_i-\eta\ge0$. Their union covers equality. A joined row can be used only on a branch that establishes the length condition for its second block.

\pg{CHECKING THE FINITE CASES}
\subsection{A certificate of infeasibility}\label{sub:certificate}
Write the linear forms on the left of the proposed nonnegative inequalities as $R_h$, with the rows for the selected sides of the branches included. For each terminal branch it suffices to exhibit an identity
\begin{equation}\label{eq:cert}
 \lambda a+\sum_h w_h R_h=0,\qquad \lambda\in\Z_{>0},\quad w_h\in\Z_{\ge0}.
\end{equation}
The identity must hold coefficient by coefficient in the $5q+3$ coordinates. At any admissible point its left side would be strictly positive. Thus the simultaneous failure of all the candidate inequalities is impossible.

\begin{center}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
\textbf{Certificate data} & \textbf{Five blocks} & \textbf{Six blocks}\\
\midrule
Coordinates &28&33\\
Initial patterns &160&384\\
One-block rows per pattern &30&60\\
Terminal contradictions &1,324&3,180\\
Terminal branches using a joined row &0&86\\
\bottomrule
\end{tabular*}
\end{center}

\key{Five blocks.} The files \code{FiveLayers00} through \code{FiveLayers19} supply lists of linear hypotheses and branch choices. Lean's \code{linarith} tactic constructs the arithmetic contradictions from the specified hypotheses. For a separate check, append $a$ to each listed support and solve the homogeneous linear system for the weights in \eqref{eq:cert}. Clear denominators and check signs and coefficients directly. Appendix~\ref{sec:example} gives a complete leaf. There are 1,236 leaves at depth three and 88 at depth four. They cover
$1236\cdot4+88\cdot2=5120=160\cdot2^5$ full direction assignments, counting the free choices at each leaf.

\key{Six blocks.} The files \code{SixAllSet00} through \code{SixAllSet23} use explicit integer weights. The trees contain 2,721 direction splits and 75 length splits, hence $384+2721+75=3180$ leaves. The 91 occurrences of joined rows belong to 86 leaves. Each requires a proved length branch for the interior block. At a leaf the decoder reads 70-bit entries, using the lower ten bits for a row index and the rest for its weight.

For the signed linear form in \eqref{eq:cert}, the checker bounds the absolute value of each coefficient by the sum of the absolute contributions before simplification. This bound must be smaller than $D=2^{96}$. It then tests the form at $(1,D,\ldots,D^{32})$. If the value is zero, its constant coefficient is divisible by $D$, hence zero by the strict bound. Divide by $D$ and repeat to establish all 33 coefficient equalities.

Thus at least one row of \eqref{eq:failure} is strictly violated. Its upper and lower estimates give \eqref{eq:raw}. The finite verification is part of the proof. It uses the supplied case files and their logical connections to the orbit estimates.

\pg{NORMALIZATION}
\section{Keeping the two bounds on one tuple}\label{sec:normalize}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:extract}]
Let $T_\lambda$ be the raw terms selected in Section~\ref{sec:cert}. Write $d=\gcd_\lambda|T_\lambda|$, $v_\lambda=T_\lambda/d$, and $h=H_0/d$ for the selected magnitude after normalization. Set $H=\max_\lambda |v_\lambda|$ and $P=\prod_\lambda R(v_\lambda)$. Dividing all entries by $d$ preserves their sum and every nonvanishing proper subsum.

\key{The common divisor.} Use the presentation $d|v_\lambda|=2^{u_\lambda}3^{w_\lambda}c_\lambda$ from Section~\ref{sec:rows}. The first boundary term is odd, so $d$ is odd. Since $R(v_\lambda)$ is coprime to 6, it divides $c_\lambda$. At least one term has $w_\lambda=0$. Use a term from the final residual pair, or its fold, retaining any factors of 3 in the coefficient $c_\lambda$. At this position $dR(v_\lambda)$ is odd and divides $2^{u_\lambda}c_\lambda$, hence divides $c_\lambda$. We obtain
\begin{equation}\label{eq:content}
 dP\le V .
\end{equation}
For five blocks there is also a direct computation. The common divisor divides the endpoint $u$, which is coprime to 6, and therefore divides both boundary quotients. Dividing the two quotients and the two endpoint factors by $d$ reduces their product by $d^4$. This is the normalization used in the five-block formalization. Coprimality with 6 also ensures that the gcd of the four raw terms equals $\gcd(|Q_i|,|Q_{i'}|,u)$.

\key{A bound on raw terms.} Each odd transition increases the state by at most a factor of two. Every endpoint is within one lap of $m\le2^a$, hence is at most $2^{2a}$. The same bound holds for $|Q_i|$. Each $F_i,J_i\le b\le2a$, so $f,f'\le4a$. The final boundary in \eqref{eq:pair} is at most $2^{8a}2^{2a}$. The first uses $L_i+L_{i'}\le a$ and $3^a<2^{2a}$. Each residual uses one outer multiplier, a jump and an endpoint, and also fits $2^{10a}$. Folding takes the difference of opposite signs. Thus $h\le H_0\le2^{10a}$.

Combining \eqref{eq:raw} and \eqref{eq:content}, cancel $d^{1000}$ to get
\[
 2^a(dP)^{1000}\le2^a V^{1000}<(dh)^{1000}
 \quad\Longrightarrow\quad 2^a P^{1000}<h^{1000}.
\]
Since $P\ge1$, this gives $2^a<H^{1000}$. Raise the strict inequality to the tenth power to obtain
\[
 hP^{10000}\le2^{10a}P^{10000}<h^{10000}.
\]
Divide by the positive $h\le H$. This proves $P^{10000}<H^{9999}$ for the very same normalized tuple, completing \eqref{eq:both}.
\end{proof}
\subsection*{A normalization test}
The list $(15,-4,-22,11)$ has $H=22$ and $P=605$. Multiplication by $3^9$ gives raw height $433026$ while the product away from 2 and 3 stays 605. The scaled list passes the second test in \eqref{eq:both}, but its primitive reduction fails. Inequality~\eqref{eq:content} accounts for the entire gcd before the height is reduced. In this example any eligible $V$ would be at least $3^9\cdot605$, already larger than the raw height. This prevents the misleading list from passing \eqref{eq:raw}.
\where{See \code{tube_normalize}, \code{full_content_paid}, \code{full_content_gap} and \code{kernel_tuple}.}

\pg{FORMAL PROOF AND CHECKS}
\section{Formal proof and reproducibility}\label{sec:formal}
\subsection{Matching the statement}
The source supplement supplies the ordinary map $C$, counts its odd inputs at times $0,\ldots,k-1$, and defines an odd step by the unique factorization of $3x+1$ into a power of two and an odd integer. Comparing two trajectories of $a$ odd steps counts each unequal exponent once. Periodicity gives the modular index used in Section~\ref{sec:intro}.

The internal cycle record \code{RowReturn} factors $a$ and $b$ by $g=\gcd(a,b)$. Taking its reduced counts to be $a/g,b/g$ constructs the record from an ordinary first return. The product $(a/g)g$ recovers $a$. This imposes no coprimality condition on the shift. A minimum over the first period is a global minimum by periodicity. The supplemental corollary \code{Seat5.elementary_period} states the bound for any specified witnessing shift, so the existential form follows immediately.

\subsection{Proof dependencies}
Paths are relative to \code{lean/} in the supplement. Cycle modules are in \code{app/CollatzLib/}.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{.31\linewidth}p{.64\linewidth}@{}}
\toprule
\textbf{Mathematical step}&\textbf{Lean entry point or module}\\
\midrule
Ordinary cycle statement & \code{review/Elementary.lean}\\
Orbit estimates & \code{FullWordFacts}, \code{OneSlopeResult}, \code{PolynomialCap}\\
Five mismatches & \code{genuine_five_witness}, \code{clean_signed}, \code{witness_cap}\\
Six mismatches & \code{no_six_escape}, \code{genuine_six_tuple}\\
Effective theorem & \code{helpers/Seat5Full.lean}, \code{checked_effective}\\
Height and constants & \code{Seat5Relation}, \code{Seat5Places}, \code{Seat5Constants}\\
Induction & \code{Split}, \code{SmoothSplit}, \code{Denominator}, \code{Descent}\\
Final application & \code{app/Seat5Conclusion.lean}, \code{Seat5.checked_period}\\
\bottomrule
\end{tabular*}
\end{center}
\subsection{Verification boundary}
The formal proof imports the theorem body from \code{Theorems.Subspace}. A proposition of the same type is used for intermediate implications. The final application supplies its proof. Lean reports only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.

A clean local build compiled the 937 core Lean modules. Nanoda~0.4.17 independently checked the five exported declarations and their dependencies, including \code{Seat5.elementary_period}. Lean separately checked \code{Referee.literal_claim} in two additional modules using direct odd-input counting and modular indexing. This last check falls outside the Nanoda export. The build used installed binaries and prebuilt Mathlib on Windows. Corollary~\ref{cor:finite} is a deduction on paper.

\subsection*{Reproduction}
The supplement documents the pinned environment, build commands and five exported declarations. Running \code{lean/rebuild.py} alone checks the source inventory. A full run requires the toolchain, an empty build directory and \code{--nanoda}. The scripts in \code{checks/} recompute the arithmetic in Sections~\ref{sec:cert} and~\ref{sec:inputs} separately.

\pg{APPENDIX / ORBIT INPUTS}
\appendix
\section{The two orbit estimates}\label{sec:inputs}
We describe the auxiliary computations used in Lemma~\ref{lem:orbit}. The formal supplement contains the full integer tables and the proofs that their checks imply each estimate.

\subsection{The reciprocal sum}
For the set $S$ of distinct odd states of the cycle, put
\[
 N(X)=\#\{z\in S:z<X\},\qquad
 T(X)=\sum_{z\in S}\max(0,1/z-1/X).
\]
For $0<X\le Y$ we have $T(Y)-T(X)\le N(Y)(1/X-1/Y)$. The check \code{basin131072} shows that every positive integer below $2^{17}$ reaches 1, so $N(2^{17})=0$. The grid in \code{OneSlopeBundle.lean} uses
\[
 X_i=(8+(i\bmod 8))\,2^{14+\lfloor i/8\rfloor},\qquad 0\le i\le2040 .
\]
At a new endpoint $X$ the four source intervals have boundaries $0,X/8,X/4,X/2,X$. Choose an earlier grid endpoint $Y$, a common number $d$ of odd moves and a parameter $t_0$. The four intervals use $t=\max(0,t_0-h)$ for $h=3,2,1,0$ respectively. The image under $d$ odd moves is injective on a cycle.

For a source interval $[L,U)$, put $M=2^{t+1}$ and $q_0=\lceil(U-L)/M\rceil$. The shortcut map divides an even input by two and sends an odd input $z$ to $(3z+1)/2$. When at most $d$ odd inputs occur in $t+1$ shortcut steps, the first $d$ odd moves consume at least $t+1$ halvings. The arithmetic test
\[
 2^d3^d U+3^d M\le 2^d M Y
\]
then forces the image below $Y$. Indeed, starting at $z<U$, the $d$th odd successor $w$ after $H\ge t+1$ halvings satisfies $w+1\le 3^d z/2^H+(3/2)^d\le Y$ by iteration (see \code{WindowGate.lean}). The remaining inputs have at least $d$ odd positions among the last $t$ steps. Each parity word fixes one residue modulo $M$. Since no odd cycle member is divisible by 3, the remaining count is at most
\[
 (q_0-\lfloor q_0/3\rfloor)\sum_{i=d}^{t}\binom{t}{i}.
\]
Thus $N(X)$ is bounded by $N(Y)$ plus the four quotas above, since the images below $Y$ are counted once. To update $T$, use the immediately preceding grid endpoint, which can differ from $Y$. The formal grid uses integer upper bounds for the tails. At $X=2^{272}$ it gives $T(X)\le20526038/10^7$ and $N(X)/X<0.00000632$.

For $r\ge34$ each of the eight bands $[2^{8r+j},2^{8r+j+1})$, $0\le j<8$, contributes at most $2\rho^r$ with $\rho=65536/84375$. This estimate uses \code{InvariantShell.lean} and \code{HighShellSum.lean} with $d=5r$ and $t=8r-1$. As $16/(1-\rho)<72$, the total is bounded by
\[
 \sum_{z\in S}1/z \le T(X)+N(X)/X+72\rho^{34} < 2.07 < 3\ln 2 .
\]
The final comparison follows from $513^{355}<2\cdot512^{355}$ and $\ln(513/512)\ge1/513$.

\pg{APPENDIX / LOGARITHMIC GAP}
\subsection{An integer lower bound for the logarithmic gap}
For $a\le b\le 2a$ and $a\le2^\ell$, let $\Lambda=b\ln 2-a\ln 3>0$. We detail the auxiliary estimate used to bound the minimum. Define
\begin{align*}
 S(z)&=(z+2)^2(z+3)^3(z+4)^2(5z+12),\\
 f(x)&=S(-x)/x^4,\qquad n=3(\ell+4),\qquad
 D_n=\lcm(1,\ldots,8n+1),\\
 I_u&=D_n\int_u^{u+1} f(x)^{2n}\frac{x-3}{x}\,dx,\qquad u=2,3 .
\end{align*}
On $[2,4]$, $|f(x)|\le1/288$. A rational certificate sets $k=\lfloor512x\rfloor$ and bounds $|c(512x)-h|$ by $|ck-h|+c$ for $c=1,5$. With $A_c(h)=|ck-h|+c$, the required 1,025 checks, one per $1024\le k\le2048$, are
\[
 288 A_1(1024)^2 A_1(1536)^3 A_1(2048)^2 A_5(6144)
 \le 512^4 k^4 .
\]
Using $D_n\le4^{8n+1}$ from \code{PoleDenominator.lean} gives
\[
 I_2\le0\le I_3,\qquad |I_u|\le4(8/9)^{2n}.
\]

Let $c_j$ be the coefficient of $z^j$ in $(z+3)S(z)^{2n}$. Expansion and integration give
\[
 I_u=R_n\ln((u+1)/u)+z_u,\qquad
 R_n=-D_n c_{8n}<0,\quad z_u\in\Z .
\]
Indeed the nonlogarithmic exponents after integration range from $-8n$ to $8n+1$, excluding zero. The factor $D_n$ clears their denominators. For $j<8n$, the coefficient $c_j$ is divisible by $12^{8n-j}$ since all coefficients of $S(12z)$ are divisible by $12^4$. This clears the negative powers at the endpoints $2,3,4$. The positivity of the coefficients and $S(1)=244800<2^{18}$ give $|R_n|\le2^{52n+4}$.

Now $(b-a)\ln(4/3)-(2a-b)\ln(3/2)=\Lambda$. Hence $R_n\Lambda$ equals an integer plus the real number
\[
 0\le (b-a)I_3-(2a-b)I_2\le4a(8/9)^{2n}<1/2,
\]
since $(8/9)^6<1/2$. The integer is negative, so $|R_n|\Lambda>1/2$. In particular $\Lambda>2^{-156\ell-630}$ since $52n+6=156\ell+630$.
\where{See \code{PoleCoefficients}, \code{PoleKernel}, \code{PoleEndpoints}, \code{PoleEstimates} and \code{PoleGap}. The formal route applies the gap to the reduced counts and then weakens the estimate to the full period.}

\pg{APPENDIX / A WORKED CERTIFICATE}
\section{One complete five-block certificate}\label{sec:example}
We give integer weights for the first leaf of \code{linear124} in \code{FiveLayers15.lean}. The sign pattern is $(1,1,0,0,0)$ and $\tau=4$. The branch uses the first copy in each of the direction choices at $i=0,1,2$. Call those forms $b_i=p_i^0+\eta-G_i-F_i$.

\subsection{Row numbering}
Use zero-based coordinates in the order $L_0,\ldots,L_4$, then the five $E_i$, the five $W_i$, the five $J_i$, $p_0^0,p_0^1,\eta$, then the five $G_i$. The following table specifies the rows needed in this leaf. Each form is written with the nonnegative side on the left.

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Row}&\textbf{Linear form}\\
\midrule
$h_0,\ldots,h_{27}$ & Coordinate with the corresponding index\\
$h_{28}$ & $a-2^{20}\eta$\\
$h_{29},h_{30}$ & $E_0+\eta-p_0^0,\quad E_4+\eta-p_4^1$\\
$h_{34}$ & $p_5^1-p_0^1+\eta$\\
$h_{36+4i}$ & $27L_i-17W_i$\\
$h_{68}$ & $a+1000\bigl(G_2+2(p_3^0+\eta)-F_3-d_2^1\bigr)$\\
$h_{82}$ & $a+1000\bigl(G_0+2(p_0^1+\eta)-W_4\bigr)$\\
\bottomrule
\end{tabular*}
\end{center}

\subsection{The contradiction}
Multiply each row by the indicated integer and sum all twenty products. Expanding the $p_i^t$ and $F_i$ as in Section~\ref{sec:rows} gives $-35\,094\,271\,237\,a$. Each product is nonnegative on this branch, whereas $a>0$.

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrlr@{}}
\toprule
\textbf{Row}&\textbf{Weight}&\textbf{Row}&\textbf{Weight}\\
\midrule
$h_6$&268814336000&$h_{34}$&171051008000\\
$h_7$&147080192000&$h_{36}$&15812608000\\
$h_8$&35216384000&$h_{40}$&8651776000\\
$h_{17}$&70432768000&$h_{44}$&4143104000\\
$h_{23}$&107816960000&$h_{52}$&5030912000\\
$h_{24}$&121734144000&$h_{68}$&35216384\\
$h_{25}$&41431040000&$h_{82}$&85525504\\
$h_{28}$&1370875&$b_0$&193342464000\\
$h_{29}$&462156800000&$b_1$&121734144000\\
$h_{30}$&171051008000&$b_2$&76647424000\\
\bottomrule
\end{tabular*}
\end{center}
This identity can be checked using only integer addition and multiplication. Check the remaining leaves with their listed supports. The formal supplement proves coverage of all branches.

\pg{REFERENCES AND PROVENANCE}
\section*{References and provenance}
\phantomsection\addcontentsline{toc}{section}{References and provenance}
\begingroup
\small
\renewcommand{\refname}{}
\makeatletter
\renewenvironment{thebibliography}[1]{%
 \list{\@biblabel{\@arabic\c@enumiv}}{\settowidth\labelwidth{\@biblabel{#1}}%
 \leftmargin\labelwidth\advance\leftmargin\labelsep\usecounter{enumiv}%
 \setlength{\itemsep}{5pt}\setlength{\parsep}{0pt}\setlength{\topsep}{4pt}}%
 \sloppy\clubpenalty4000\widowpenalty4000}{\endlist}
\makeatother

\endgroup

\subsection*{Formal supplement}
S. Gashi, \emph{Effective bounds for Collatz cycles with five or six rotation mismatches}, Lean supplement, version~1.0, \code{Collatz-Lean-v1.0.zip}. The archive contains the case certificates, the Lean proof and its dependency sources, the separate statement check and the arithmetic audits. It includes attribution and license notices for the external proof sources. The build uses Lean~4.36.0 and Mathlib revision \code{fc4f59e5}.

\subsection*{How to locate the theorem}
Start with \code{lean/review/Elementary.lean} for the ordinary first-return theorem. For the definition of $d(j)$ in the separate check, see \code{independent/RefereeBridge.lean}. The existential formulation appears in \code{independent/RefereeClaim.lean}.\par
\medskip
{\sffamily\footnotesize\color{graytext}SHA-256 of the version 1.0 proof archive\par}
{\ttfamily\footnotesize 8a2a2740e668abd386a5bef0cfc794640c262737d7b9eced02882805b1aeb060\par}
\end{document}